\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=31mm,top=28mm,bottom=30mm,footskip=13mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Additive polynomial images over maximal and extremal valued fields},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Valuation theory},
  pdfkeywords={maximal valued fields, extremal valued fields, additive polynomials, spherical completeness, optimal approximation, Frobenius}
}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\powp}{^{[p]}}
\newcommand{\gen}[1]{\left\langle #1\right\rangle_K}
\newcommand{\minv}{v_{\min}}
\newcommand{\Km}{K^m}
\newcommand{\Kn}{K^n}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{\vspace{-18pt}\LARGE Additive polynomial images over maximal\\
  and extremal valued fields}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026; expanded December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every maximal valued field \(K\) and every additive polynomial map
\(P\colon K^n\to K^m\) with \(n,m\ge1\) finite, the image is spherically
complete for the minimum coordinate valuation and admits a best
approximation to every target. This answers the additive part of
Kuhlmann's Open Problem~2 and a question of van den Dries and Kuhlmann.
In positive characteristic the proof uses a linear retraction that
preserves the required Frobenius powers without lowering valuations.
Over every extremal valued field, best approximation holds on every
nonempty set defined by finitely many weak valuation lower bounds
on affine additive polynomials, including equations. This removes the finite \(p\)-degree
hypothesis in a theorem of Anscombe and Kuhlmann. For a nonzero
additive system over a nontrivially valued henselian field of
characteristic \(p>0\) with separable completion, we determine the
optimal slope in strong approximation. We also give its sharp upper
bound in terms of the column degrees, the number of equations and
the \(p\)-degree of the field. The last precision at which correction
can fail is eventually affine for every such system if and only if
the field is inseparably defectless.
\end{abstract}

\section{The approximation problem}\label{sec:intro}

Given a polynomial map \(P\) and a target \(b\), how closely can one
approximate all coordinates of \(b\) with a single input to \(P\)?
Write the valuation of a field \(K\) additively, with value group
\(\Gamma=vK\) and \(v(0)=\infty\). On a finite power of \(K\) put
\[
   \minv(y)=\min_i v(y_i).
\]
A best approximation maximizes the precision \(\minv(b-P(x))\), with
\(\infty\) for an exact solution. The image has the \emph{optimal
approximation property} if every target has a best approximation.

A valued field is \emph{maximal} if it has no proper valued extension
preserving its value group and residue field.
Equivalently, it is spherically complete
\cite{Kaplansky,KuhlmannPower}. For a subset \(Y\) of \(\Km\), spherical
completeness means that every nonempty nest of relative closed balls
\[
   B_Y(a,\alpha)=\{y\in Y:\minv(y-a)\ge\alpha\},
   \qquad a\in Y,\quad \alpha\in\Gamma\cup\{\infty\},
\]
has nonempty intersection. A nest is a family totally ordered by inclusion.

\begin{maintheorem}\label{thm:main}
Let \(K\) be a maximal valued field of any characteristic. For all finite
\(n,m\ge 1\) and every additive polynomial map \(P\colon\Kn\to\Km\),
the image \(P(\Kn)\) is spherically complete. For each \(b\in\Km\)
there is \(x_0\in\Kn\) such that
\[
   \minv(b-P(x_0))=\max_{x\in\Kn}\minv(b-P(x)).
\]
There is no restriction on valuation rank, residue field or imperfection degree.
\end{maintheorem}

An additive polynomial map satisfies \(P(X+Y)=P(X)+P(Y)\) as a
polynomial identity. Each coordinate splits as the sum of its restrictions
to the coordinate axes. In characteristic \(p>0\) the resulting maps have
the form
\begin{equation}\label{eq:form}
   P(x)=\sum_{j=1}^n\sum_{\ell=0}^h a_{j\ell}x_j^{p^\ell},
      \qquad a_{j\ell}\in\Km .
\end{equation}
Indeed, if \(d=p^s u\) with \(p\nmid u\), then the coefficient of
\(T^{p^s}\) in \((1+T)^d=(1+T^{p^s})^u\) is nonzero.
For \(u>1\) this is an intermediate coefficient, which additivity
excludes. In characteristic zero only linear terms survive. Over an
infinite field it suffices to assume additivity on \(K\)-points.
Over a finite field the valuation is trivial and the conclusions hold for
every nonempty image.

\subsection*{The scalar question}

Kuhlmann asked in 1999 whether the image of every multivariable additive
polynomial over a maximal field is spherically complete
\cite[Open Problem~2]{KuhlmannList}. In the first part of
\cite[Open Problem~2]{KuhlmannAdd}, he asks in positive characteristic
whether \(v(f(x)+c)\) attains a maximum on \(\Kn\) for every additive
polynomial \(f\) and every \(c\in K\). Such translates are called
\(p\)-polynomials. Taking \(m=1\) and \(b=-c\) in
Theorem~\ref{thm:main} gives the desired maximum.

For a scalar additive polynomial, the image in \eqref{eq:form} is a sum of
one-variable images. Each summand is spherically complete, and Kuhlmann
proved the conclusion for sums satisfying his pseudo-directness
condition. The condition controls cancellation
between summands of the same value
\cite[Lemma~13 and Theorem~15]{KuhlmannPower}. Van den Dries and Kuhlmann
\cite[Theorem~1]{DriesKuhlmann} used local compactness to prove optimal
approximation for every scalar additive polynomial over \(\F_q((t))\).
Immediately after their theorem they asked whether the same holds over
all maximal valued fields. Theorem~\ref{thm:main} gives this extension.

Two other scalar results in characteristic \(p>0\) concern different
classes of fields. Durhan \cite[Theorem~1.2]{Durhan} proved optimal
approximation over perfect algebraically maximal fields.
Anscombe and Kuhlmann \cite[Theorem~3.4]{AnscombeKuhlmann} proved it
over extremal fields with \([K:K^p]<\infty\). Here \(K\) is
\emph{extremal} if \(v(f)\) attains a maximum on \(\OO_K^n\) for every
polynomial \(f\) over \(K\) in any finite number of variables
\cite[Definition~3.1]{Azgin}. The difficulty is that the inputs in
the approximation problem range over the whole field.
To see the scope of Theorem~\ref{thm:main}, take
\(k=\F_p(u_1,u_2,\ldots)\) with algebraically independent \(u_i\) and
\(K=k((t))\). Completeness and discreteness imply maximality, since
a nest either has a smallest ball or has a sequence of bounds tending
to infinity. The elements \(u_i\) are independent over \(k^p\) and
remain independent over \(K^p\) by comparison of coefficients.
Thus \(K\) has infinite residue field and \([K:K^p]=\infty\).

Our second result, Theorem~\ref{thm:extremal}, gives optimal approximation
over every extremal field. It answers the question about infinite
\(p\)-degree following Theorem~1.9 in the authors' manuscript
\cite[pp.~4--5]{AnscombeKuhlmann}. We also give an imperfect
non-extremal example answering the question after their Corollary~1.11.
The two field hypotheses
play different roles. Spherical completeness of all images would
already force maximality by taking the identity map.

\begin{example}[A common input]\label{ex:common}
Over \(K=\F_2((t))\), with \(v(t)=1\), consider
\[
   P(x,y,z)=\bigl(x^2+t y^2,\ z^2+(t+t^2)y^2\bigr).
\]
Each coordinate is onto. Split a Laurent series into its even and odd
powers of \(t\) and use \(z^2+(t+t^2)y^2=(z+ty)^2+t y^2\) for the second
coordinate. Yet the sum of the outputs is \((x+z+ty)^2\).
In fact \((a,d)\) belongs to the image exactly when \(a+d\) is a square.
Given \(a=x^2+ty^2\) and \(a+d=s^2\), take \(z=x+ty+s\).

The target \((0,t)\) has best precision \(1\), attained at the origin.
Greater precision would approximate \(t\) by a square to order greater
than \(1\), which is impossible.

More generally, if \(a+d\) is not a square, let \(r\) be its least odd
exponent with nonzero coefficient. No square can match this coefficient.
Write \(s^2\) for the even part of \(a+d\). The image point
\((a,a+s^2)\) attains precision \(r\), and a better approximation would
give a square agreeing with \(a+d\) through exponent \(r\).
\end{example}

\subsection*{Proof strategy}

For a nest of balls in the image, every finite list of ball conditions
holds at a single input. An ultrapower supplies an input for the
entire nest in an extension \(L\) of \(K\). To bring it back
to \(K\), we need a projection \(\pi\) that never lowers valuations.
Already for \(X^p-X\), linearity alone leaves a gap between
\(\pi(x^p)-\pi(x)\) and \(\pi(x)^p-\pi(x)\).

We construct the projection on a finite-dimensional space containing
the powers in use. A separated basis controls the linear part of the
equations for \(\pi\). We first solve the congruences whose bounds lie
in \(vK\), then correct all equations by a strict contraction, even when
some basis vectors have values outside \(vK\).

For extremal fields we use a different argument. A change of variables
makes the sum of the leading monomials injective. We bound cancellation
in this sum even when the degrees differ. At the other end of the
calculation we split equations with zero linear part into equations of
smaller degree. This lets us correct an approximate solution while
retaining its precision at the target. Theorem~\ref{thm:slope} measures
the exact cost of this correction. Each round of splitting can cost
a factor of \(p\) in precision, but only the rounds needed to recover
all the independent linear parts count towards the slope. Finally,
to determine the exact threshold in Theorem~\ref{thm:threshold}, we
use changes of variables twice in opposite ways. To bound inputs
we lower the highest degrees. To describe the image near zero we
raise the lowest degrees.

\section{Simultaneous approximation}\label{sec:simultaneous}

We work in the language of fields with the relation \(v(u)\ge v(w)\).
Write \(K\preccurlyeq L\) for an elementary extension in this language.
Thus a first-order formula with parameters in \(K\) has the same truth
value in both fields. Identify \(\Gamma\) with its ordered subgroup in
\(\Lambda=vL\). Comparisons with \(v(a)\) for \(a\in K^\times\) use parameters from
\(K\). A value in \(\Lambda\setminus\Gamma\) has no such representative.

\begin{theorem}[Local retraction]\label{thm:retraction}
Let \(K\) be maximal of characteristic \(p>0\), let
\(K\preccurlyeq L\), and set \(F(z)=z^p\).
Suppose \(D,V\) are finite-dimensional \(K\)-subspaces of \(L\) with
\[
     K\subseteq D\subseteq V,\qquad F(D)\subseteq V.
\]
Then there is a \(K\)-linear map \(\pi\colon V\to K\) such that
\begin{equation}\label{eq:retraction}
  \pi(1)=1,\qquad v(\pi z)\ge v(z)\quad(z\in V),\qquad
  \pi(z^p)=\pi(z)^p\quad(z\in D).
\end{equation}
The valuation inequality holds in \(\Lambda\cup\{\infty\}\).
\end{theorem}

We prove Theorem~\ref{thm:retraction} in Section~\ref{sec:construction}.
In fact we need only that \(K\) be existentially closed in \(L\) as a
valued field. This means that any finite system of polynomial equations
and valuation comparisons, strict or weak, over \(K\) solvable in \(L\)
is solvable in \(K\). We use this observation also for Lemma~\ref{lem:frobenius}.
In characteristic zero we use only the first two properties, which
follow from Lemma~\ref{lem:separated} below. We give the deduction of
the approximation theorem first to explain the choice of \(D\) and \(V\).

Call a translate of an additive polynomial \emph{affine additive}.
In positive characteristic its \emph{height} is at most \(h\) if its
nonconstant terms have the form in \eqref{eq:form} with \(\ell\le h\).
For affine linear expressions in characteristic zero, use height zero.

\begin{theorem}[Simultaneous realization]\label{thm:realization}
A valued field \(K\) is maximal if and only if the following holds for
each finite \(n\ge 1\) and \(h\ge 0\). Let \(\mathcal C\) be any family
of conditions on the same tuple \(x\in\Kn\), each of the form
\begin{equation}\label{eq:conditions}
   v(g(x))\ge\alpha \qquad\text{or}\qquad v(g(x))>\alpha ,
   \qquad \alpha\in\Gamma\cup\{\infty\},
\end{equation}
where \(g\) is an affine additive polynomial over \(K\) of height at most
\(h\). If every finite subfamily has a solution in \(K\), then
\(\mathcal C\) has a solution in \(K\).
\end{theorem}

\begin{proof}
Assume \(K\) maximal. Index a family of solutions \(x_t\) by the finite
subsets \(t\) of \(\mathcal C\), choosing \(x_t\) to solve \(t\).
The tails \(\{t:t\supseteq t_0\}\) have the finite intersection property.
Choose an ultrafilter \(\mathcal U\) containing them, and take the
field \(L\) of \(K\)-valued families modulo equality on a member of
\(\mathcal U\). A nonzero class has an inverse by inverting on its
nonzero coordinates. On nonzero classes use the valuation
\[
          v([a_t])=[v(a_t)]\in\Gamma^{\,I}/\mathcal U,
          \qquad I=\{t\subseteq\mathcal C:t\text{ finite}\},
\]
ignoring the exceptional zero coordinates. The order is given by
comparison on a member of \(\mathcal U\). The ultrafilter makes it
total, and the valuation laws hold coordinatewise. Embed \(K\) by
constant families. Any finite system as above true of classes holds
on a common member of \(\mathcal U\), hence at some index in \(K\).
This proves the required existential closedness. In particular,
\(\xi=[x_t]\) satisfies the family, reading a bound in \(\Gamma\) via
a representative in \(K^\times\). A weak bound at \(\infty\) means
equality to zero, and a strict one is impossible.

In characteristic \(p>0\) take
\[
   V_i=\gen{1,\ \xi_j^{p^\ell}:1\le j\le n,\ 0\le\ell\le i}
   \quad (i\ge 0),\qquad V_{-1}=K .
\]
Here brackets denote linear span. Set \(V=V_h\) and \(D=V_{h-1}\).
Since \(F\) is additive and \(F(au)=a^p F(u)\), we have
\(F(D)\subseteq V\). Apply the existential-closure form of
Theorem~\ref{thm:retraction} proved in Section~\ref{sec:construction}
and set \(x_j=\pi(\xi_j)\). Iterating \eqref{eq:retraction} gives
\[
    \pi(\xi_j^{p^\ell})=x_j^{p^\ell}\quad(0\le\ell\le h),
    \qquad
    g(x)=\pi\bigl(g(\xi)\bigr)
\]
for every \(g\) in the family. The valuation inequality therefore
preserves each bound, including each strict one. In characteristic
zero the same conclusion follows by projecting
\(\gen{1,\xi_1,\ldots,\xi_n}\) linearly onto \(K\) as above.

Conversely, the conditions \(v(x-a)\ge\alpha\) for the balls of a nest
in \(K\) are finitely satisfiable. The assertion for \(n=1\) and \(h=0\)
gives a common point, proving spherical completeness.
\end{proof}

The same proof allows \(v(g(x))\in S\) for any final segment
\(S\subseteq\Gamma\cup\{\infty\}\), and finite disjunctions of such
conditions. Indeed, for each \(g\) the inequality
\(v(g(x))\ge v(g(x_t))\) holds on a member of \(\mathcal U\).
For one disjunction, intersect these finitely many members with the
tail on which the disjunction holds. This avoids interpreting a cut
of \(\Gamma\) in a larger group.

\begin{corollary}[Constrained images]\label{cor:constrained}
Let \(K\) be maximal. Suppose \(X\subseteq\Kn\) is a nonempty solution
set of a family as in Theorem~\ref{thm:realization}. For any affine
additive map \(P\colon\Kn\to\Km\), the set \(P(X)\) is spherically
complete and every \(b\in\Km\) has a best approximation in \(P(X)\).
\end{corollary}

\begin{proof}
For each ball \(B_{P(X)}(a,\alpha)\) of a nest, add to the conditions
defining \(X\) the \(m\) inequalities
\[
                v(P_i(x)-a_i)\ge\alpha\qquad(1\le i\le m).
\]
The heights still have a common finite bound. Given a finite selection,
take a preimage in \(X\) of the center of the smallest ball involved.
It satisfies every selected condition, even if only some coordinates of a
ball were selected. If no ball occurs, take any point of \(X\).
Theorem~\ref{thm:realization} supplies one input for the entire nest.

For any target \(b\), the relative balls with centers \(a\in P(X)\)
and bounds \(\minv(b-a)\) are nested by the ultrametric inequality.
A common point is a best approximation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take \(X=\Kn\) in Corollary~\ref{cor:constrained}.
\end{proof}

In particular, coordinate projections are allowed. Auxiliary unknowns
in equations or ball conditions can be included in the original tuple
and then projected away, provided the total tuple is finite and the
heights are bounded.

\subsection*{Why the two conclusions are equivalent}

The last argument works for any nonempty spherically complete subset
\(Y\). Conversely, suppose the ambient space is spherically complete
and \(Y\) has optimal approximation. For any nest in \(Y\) take the ambient
balls with the same centers and bounds. Any two meet at a point of
the smaller relative ball, so they form a nest. Let \(b\) be a common
ambient point. A best approximation to \(b\) in \(Y\) is at least as
close to \(b\) as each center, hence lies in every relative ball.
In our setting the ambient space \(\Km\) is spherically complete by
the product argument below.

\section{Valuation bounds on finite-dimensional spaces}\label{sec:linear}

Throughout this section \(K\) is maximal. We allow values in an ordered
abelian group \(\Lambda\) containing \(\Gamma\). This is necessary even
when the coordinates of a vector lie in \(K\), since the weights will be
valuations of elements of \(L\).

\begin{lemma}[Balls defined by cuts]\label{lem:cuts}
Allow balls in \(K\) of the form
\[
     B(a,S)=\{x\in K:v(x-a)\in S\},
\]
where \(S\) is a final segment of \(\Gamma\cup\{\infty\}\) containing
\(\infty\). Every nonempty nest of these balls has a common point.
The same holds on \(K^s\) for the weighted valuation
\[
       w_\lambda(x)=\min_{1\le j\le s}\bigl(v(x_j)+\lambda_j\bigr),
       \qquad \lambda_j\in\Lambda ,
\]
using final segments of \(\Lambda\cup\{\infty\}\) containing \(\infty\).
\end{lemma}

\begin{proof}
Any point of a ball can serve as its center by the ultrametric inequality.
If there is a smallest ball, take its center. Otherwise, for each pair
\(C\subsetneq B\) in the nest choose \(c\in C\) and \(b\in B\setminus C\).
After recentering both balls at \(c\), the value \(v(c-b)\) belongs to
the final segment of \(B\) and lies below every value in that of \(C\).
Hence
\[
        C\subseteq\{x\in K:v(x-c)\ge v(c-b)\}\subseteq B.
\]
Any two of the intermediate closed balls meet, because their inner
balls \(C\) are comparable. Intersecting closed balls are nested, so
spherical completeness gives a point in all the intermediate balls.
Each original ball contains one of them.

A weighted ball is a product of balls of the first kind. Indeed,
\(w_\lambda(x-a)\) belongs to a final segment precisely when each
\(v(x_j-a_j)+\lambda_j\) does. Intersect the resulting coordinate
nests separately.
\end{proof}

On a valued \(K\)-vector space let \(w\) denote the valuation, with
\(w(az)=v(a)+w(z)\) and \(w(z+z')\ge\min\{w(z),w(z')\}\).
As usual, \(w(z)=\infty\) exactly when \(z=0\).
A family of nonzero vectors \(b_1,\ldots,b_s\) is \emph{separated}
(or valuation independent) over \(K\) if
\begin{equation}\label{eq:sep}
    w\left(\sum_j a_j b_j\right)=\min_j\{v(a_j)+w(b_j)\}
                       \qquad(a_j\in K).
\end{equation}
We recall the finite-dimensional argument for valuation bases
\cite{Cubides}, keeping track of a prescribed initial family.

\begin{lemma}\label{lem:separated}
In a finite-dimensional valued \(K\)-vector space with values in
\(\Lambda\cup\{\infty\}\), every separated family extends to a
separated basis.
\end{lemma}

\begin{proof}
Let \(W\) be its span and \(z\) a vector outside \(W\). In the
coordinates of the family, \(W\) is a weighted product as in
Lemma~\ref{lem:cuts}. For \(u\in W\) consider
\[
     C_u=\{u'\in W:w(u'-u)\ge w(z-u)\}.
\]
Since \(w(u-u')\ge\min\{w(z-u),w(z-u')\}\), these balls form a nest.
Take \(u_0\) in their intersection, or \(u_0=0\) if \(W=0\).
Then \(w(z-u_0)\ge w(z-u)\) for all \(u\in W\).
For \(a\in K^\times\) and \(u\in W\), cancellation in
\(a(z-u_0)+u\) beyond the minimum would force the two summands to
have equal value. Dividing by \(a\) would make \(u_0-u/a\) a better
approximation to \(z\). Thus adjoining \(z-u_0\) preserves separation.
Repeat until the family spans.
\end{proof}

For finite-dimensional \(V\subseteq L\) containing \(1\), extend \(1\) to a
separated basis. Fix \(1\) and send the other vectors to zero. By
\eqref{eq:sep} this gives the retraction used in characteristic zero.

\subsection*{A right inverse with prescribed bounds}

Ordinary row rank does not suffice for the next step. Over
\(\F_p((t))\) the matrix with rows \((1,0)\) and \((1,t)\) is invertible,
but its inverse has an entry of value \(-1\). With all weights zero,
subtracting the two rows raises the value. The hypothesis below rules
out exactly this cancellation.

\begin{lemma}[Weighted right inverse]\label{lem:inverse}
Let \(A\in K^{r\times s}\), with \(\beta_i,\gamma_j\in\Lambda\).
Suppose that for all \(u\in K^r\),
\begin{equation}\label{eq:rows}
    \min_j\left\{v\left(\sum_{i=1}^r u_i A_{ij}\right)+\gamma_j\right\}
          =\min_i\{v(u_i)+\beta_i\}.
\end{equation}
There exists \(J\in K^{s\times r}\) such that
\begin{equation}\label{eq:inverse}
          AJ=I_r,\qquad v(J_{ji})\ge\gamma_j-\beta_i
          \quad(1\le j\le s,\ 1\le i\le r).
\end{equation}
\end{lemma}

\begin{proof}
Equip the space of rows \(K^s\) with \(w_\gamma\).
By \eqref{eq:rows} the rows \(A_i\) are separated and have values
\(\beta_i\). Extend them to a separated basis by
Lemma~\ref{lem:separated}. Let \(J_{ji}\) be the coefficient of \(A_i\)
in the expansion of the \(j\)-th coordinate row \(e_j\) in this basis.
Expanding \(A_k=\sum_j A_{kj}e_j\) gives
\(\sum_j A_{kj}J_{ji}=\delta_{ki}\).
Separation in the expansion of \(e_j\) gives
\(\gamma_j=w_\gamma(e_j)\le v(J_{ji})+\beta_i\).
\end{proof}

\subsection*{Separation under Frobenius}

Let \(K\preccurlyeq L\) and \(\operatorname{char} K=p>0\). If the
coefficients of a combination of \(b_i^p\) were all \(p\)-th powers in
\(K\), one could simply take a \(p\)-th root and use separation of the
\(b_i\). For general coefficients it suffices to change basis in their
finite span over \(K^p\).

\begin{lemma}\label{lem:frobenius}
If \(b_0,\ldots,b_r\in L\) are separated over \(K\), so are
\(b_0^p,\ldots,b_r^p\).
\end{lemma}

\begin{proof}
Fix \(c_0,\ldots,c_r\in K\), not all zero. The field \(K^p\) is
spherically complete, since Frobenius identifies the balls of \(K\)
with those of \(K^p\), multiplying all bounds by \(p\).
By Lemma~\ref{lem:separated} over \(K^p\), choose a separated
\(K^p\)-basis \(d_1,\ldots,d_q\) of the span of the \(c_i\) and write
\(c_i=\sum_k d_k a_{ki}^p\) with \(a_{ki}\in K\).
In \(K\) we have the identity
\begin{equation}\label{eq:transfer}
  v\left(\sum_k d_k z_k^p\right)=\min_k\{v(d_k)+p\,v(z_k)\}
                       \qquad\text{for all }z_1,\ldots,z_q .
\end{equation}
If this failed in \(L\), the sum would have value strictly greater than
that of some specified summand. This single strict comparison would
have a solution in \(K\), contradicting separation. Thus
\eqref{eq:transfer} holds in \(L\). Substituting
\(z_k=\sum_i a_{ki}b_i\) and using separation twice gives
\begin{align*}
   v\left(\sum_i c_i b_i^p\right)
     &=\min_k\left\{v(d_k)+p\,v\left(\sum_i a_{ki}b_i\right)\right\}\\
     &=\min_{k,i}\{v(d_k)+p\,v(a_{ki})+p\,v(b_i)\}\\
     &=\min_i\{v(c_i)+p\,v(b_i)\}.
\end{align*}
The case of zero coefficients is immediate.
\end{proof}

Some transfer hypothesis matters here. If \(K=\F_p((t))\) and \(u^p=t\), then
\(1,u\) in \(K(u)\) are separated by their distinct value cosets
modulo \(vK\), while \(1,u^p\) are dependent over \(K\).

\section{Construction of the retraction}\label{sec:construction}

The unknowns are the images in \(K\) of the members of a separated
basis. We first choose these images so that the error in each Frobenius
equation has value strictly greater than its prescribed row weight.

\begin{proof}[Proof of Theorem~\ref{thm:retraction}]
Extend \(1\) first to a separated basis of \(D\), then to one of
\(V\), using Lemma~\ref{lem:separated}. Write these bases as
\[
    1,b_1,\ldots,b_r \qquad\text{and}\qquad 1,b_1,\ldots,b_s.
\]
If \(r=0\), send every \(b_j\) to zero and fix \(1\). Assume \(r>0\)
and put \(\gamma_j=v(b_j)\), \(\beta_i=p\gamma_i\) for \(i\le r\).
Since \(F(D)\subseteq V\), write
\begin{equation}\label{eq:expansion}
     b_i^p=c_i+\sum_{j=1}^s A_{ij}b_j
         \qquad(1\le i\le r),\qquad c_i,A_{ij}\in K.
\end{equation}
Let \(E\colon K^s\to K^r\) select the first \(r\) coordinates and write
\(u\powp\) for the column of \(p\)-th powers of the entries of \(u\).
For a retraction fixing \(1\), the desired values \(y_j=\pi(b_j)\)
must satisfy
\begin{equation}\label{eq:goal}
      v(y_j)\ge\gamma_j\quad(1\le j\le s),\qquad
      (Ey)\powp=c+Ay .
\end{equation}

\smallskip
\noindent\emph{The linear part.}
Separation in \eqref{eq:expansion} gives
\begin{equation}\label{eq:bounds}
      v(c_i)\ge\beta_i,\qquad v(A_{ij})+\gamma_j\ge\beta_i .
\end{equation}
For \(u\in K^r\), set \(\mu=\min_i\{v(u_i)+\beta_i\}\).
Then \(v(\sum_i u_i c_i)\ge\mu\).
Lemma~\ref{lem:frobenius} gives separation of
\(1,b_1^p,\ldots,b_r^p\), so
\begin{equation}\label{eq:subtract}
   v\left(\sum_i u_i b_i^p-\sum_i u_i c_i\right)
        =\min\left\{\mu,v\left(\sum_i u_i c_i\right)\right\}
        =\mu .
\end{equation}
Including \(1\) in the separated family rules out cancellation even
when the constant term has value exactly \(\mu\). Expanding the
difference by \eqref{eq:expansion} and using separation of the \(b_j\)
now yields \eqref{eq:rows}. Choose \(J\) as in Lemma~\ref{lem:inverse}.

\smallskip
\noindent\emph{The initial congruences.}
Set \(S=\{j:1\le j\le s,\ \gamma_j\in\Gamma\}\). We seek an initial
choice \(y^0\in K^s\), zero off \(S\), such that
\begin{equation}\label{eq:residue}
 \begin{aligned}
        v(y_j^0)&\ge\gamma_j &&(j\in S),\\
   v\left((y_i^0)^p-c_i-\sum_{j\in S} A_{ij}y_j^0\right)
             &>\beta_i &&(i\in S,\ i\le r).
 \end{aligned}
\end{equation}
For these rows, any omitted nonzero term \(A_{ij}b_j\) has value
strictly greater than \(\beta_i\). Indeed, equality in
\eqref{eq:bounds} would imply \(\gamma_j=\beta_i-v(A_{ij})\in\Gamma\).
Consequently the tuple \((b_j)_{j\in S}\) satisfies
\eqref{eq:residue} in \(L\). All bounds displayed in
\eqref{eq:residue} have representatives in \(K^\times\).
Existential closedness gives a simultaneous solution in \(K\).

For a remaining row \(i\le r\) with \(i\notin S\), we claim that
\(\beta_i\notin\Gamma\). Otherwise, write \(p\gamma_i=v(a)\) with
\(a\in K^\times\). The formula \(\exists z\ne 0\ (v(z^p)=v(a))\)
holds in \(L\), hence in \(K\). Torsion-freeness of \(\Lambda\)
forces \(v(z)=\gamma_i\) for this base-field solution, a contradiction.
By \eqref{eq:bounds} each term of \(c_i+\sum_j A_{ij}y_j^0\) has
value at least \(\beta_i\). Each value lies in
\(\Gamma\cup\{\infty\}\), so the inequality is strict. Since
\(y_i^0=0\) in these rows, we have obtained
\begin{equation}\label{eq:error}
       e=(Ey^0)\powp-c-Ay^0,\qquad v(e_i)>\beta_i
                                      \quad(1\le i\le r).
\end{equation}
This also covers \(S=\varnothing\). Only bounds in \(\Gamma\) were
used in the transfer to \(K\).

\noindent\emph{Correction.}
On columns use the negative of the row weights. Put
\[
   w(z)=\min_j\{v(z_j)-\gamma_j\},\qquad
   w'(d)=\min_i\{v(d_i)-\beta_i\}.
\]
By \eqref{eq:inverse}, \(w(Jd)\ge w'(d)\), and \(\beta_i=p\gamma_i\)
gives \(w'((Ez)\powp)\ge p\,w(z)\). On \(B=\{z\in K^s:w(z)>0\}\) set
\begin{equation}\label{eq:correction}
                         Tz=J\bigl(e+(Ez)\powp\bigr).
\end{equation}
By \eqref{eq:error}, \(w(Tz)\ge\min\{w'(e),p\,w(z)\}>0\).
For distinct \(z,z'\in B\), additivity of Frobenius gives
\begin{equation}\label{eq:contract}
             w(Tz-Tz')\ge p\,w(z-z')>w(z-z').
\end{equation}

Strict improvement need not be cofinal. In lexicographic \(\Z^2\),
\(p^k(0,1)<(1,0)\) for all \(k\). We give the fixed point argument
\cite[Theorem~2]{Priess}. If \(T\) has no fixed point, put
\[
      \rho_z=w(Tz-z),\qquad
      C_z=\{u\in K^s:w(u-z)\ge\rho_z\}\qquad(z\in B).
\]
Each \(\rho_z\) is finite and positive, so \(C_z\subseteq B\).
For \(u\in C_z\), write \(Tu-u=(Tu-Tz)+(Tz-z)+(z-u)\).
By \eqref{eq:contract} and the ultrametric inequality,
\(\rho_u\ge\rho_z\), whence \(C_u\subseteq C_z\).
In particular \(Tz\in C_z\) and \(\rho_{Tz}>\rho_z\), so
\(z\notin C_{Tz}\) and \(C_{Tz}\subsetneq C_z\).
Choose a maximal nest of these balls by Zorn's lemma.
It has a common point \(u\) by Lemma~\ref{lem:cuts} with weights
\(-\gamma_j\). Now \(C_{Tu}\subsetneq C_u\), and \(C_u\) is contained
in every ball of the nest. Adjoining \(C_{Tu}\) contradicts maximality.

Take a fixed point \(z\in B\) and put \(y=y^0+z\). Then
\(v(y_j)\ge\gamma_j\), and \(AJ=I_r\) gives
\[
    (Ey)\powp-c-Ay=e+(Ez)\powp-Az=0 .
\]
Define \(\pi\) linearly by \(\pi(1)=1\) and \(\pi(b_j)=y_j\).
By \eqref{eq:goal} no term in a basis expansion loses value under
\(\pi\). Separation identifies the least term value with the original
value, so \(v(\pi x)\ge v(x)\) on \(V\).
By \eqref{eq:expansion} and \eqref{eq:goal}, \(\pi\) commutes with
Frobenius on the basis of \(D\), hence on \(D\) by additivity and the
identity \(F(au)=a^pF(u)\).
\end{proof}

\subsection*{An alternative lift by a simple zero}

For the original elementary extension hypothesis there is a second
proof of the correction step. Extend \eqref{eq:correction} to \(L^s\). The field \(K\)
is henselian by maximality, hence \(L\) is henselian by elementarity.
Choose \(s_j\in L^\times\) of value \(\gamma_j\) and set \(z_j=s_j u_j\).
Then \(Tz=z\) becomes
\[
     u_j-\sum_{i=1}^r s_j^{-1}J_{ji}s_i^p u_i^p=s_j^{-1}(Je)_j
                                  \qquad(1\le j\le s).
\]
By \eqref{eq:inverse} and \eqref{eq:error} the coefficients are integral
and the right-hand sides have positive valuation. The residual zero at
the origin has identity Jacobian. Multivariate Hensel lifting \cite{Hensel} gives
\(v(u_j)>0\), hence \(v(z_j)>\gamma_j\).

For descent, differences of solutions of \(Tz=z\) are fixed by
\(x\mapsto J(Ex)\powp\).
Any \(\F_p\)-independent family of fixed vectors is \(L\)-independent.
Otherwise normalize a shortest linear relation to have first coefficient
\(1\), apply the map and subtract. Minimality gives \(a^p=a\) for
every coefficient \(a\), a contradiction. All fixed vectors belong to
the image of \(J\), of dimension \(r\) over \(L\). Thus \(Tz=z\)
has at most \(p^r\) solutions in \(L\). The unscaled equations have parameters in
\(K\), so if \(L\) has \(k\) solutions, elementarity gives \(k\)
distinct solutions in \(K\). These exhaust the solutions in \(L\),
including the one just constructed.

\section{Best approximation over extremal fields}\label{sec:extremal}

\begin{maintheorem}\label{thm:extremal}
Let \(K\) be an extremal valued field and \(n,m\ge1\) finite.
Let \(X\subseteq K^n\) be nonempty and defined by finitely many
conditions \(v(g(x))\ge\alpha\), with \(g\) affine additive and
\(\alpha\in\Gamma\cup\{\infty\}\). For every affine additive map
\(P\colon K^n\to K^m\) and every \(b\in K^m\), the function
\(\minv(b-P(x))\) attains a maximum on \(X\).
\end{maintheorem}

Taking no conditions gives the whole-field assertion. Even for a scalar
output this requires a passage from the valuation ring to the field.
Van den Dries and Kuhlmann \cite[Lemmas~3--5]{DriesKuhlmann} first
reduce the leading terms and then equalize their degrees.
Anscombe and Kuhlmann \cite[Proposition~3.3 and Theorem~3.4]{AnscombeKuhlmann}
use a basis of \(K\) over a field of powers in the latter step.
We keep the different degrees. Only the coefficients of the map
have to be expanded in a basis. Lemma~\ref{lem:bounded} will allow
us to bound the inputs for the relevant outputs. We then penalize
errors in the constraints and correct the remaining errors using
Theorem~\ref{thm:slope}. For this last step we need only the upper
bound in \eqref{eq:repair}.

Write \(\nu=\minv\) on any finite power. A set of vectors is
\emph{bounded} if \(\nu\) is bounded below on it. A box is a product
of finitely many sets \(a\OO_K\), \(a\in K^\times\).
We may suppose the valuation nontrivial. In characteristic zero the
arguments below use only linear maps, with all exponents equal to \(1\).

\subsection*{From bounded outputs to bounded inputs}

The following estimate is the only one we need for extracting
coefficients. In characteristic \(p>0\), if \(d_1,\ldots,d_l\in K\)
are linearly independent over \(K^p\), there is \(C\in\Gamma\) such that
\begin{equation}\label{eq:extract}
          v\left(\sum_k d_k z_k^p\right)\le p\,\nu(z)+C .
\end{equation}
For \(z\ne0\), divide the entries by one of least value. With this
entry fixed at \(1\), the resulting polynomial has no zero on the
integral box. By extremality its value has a finite maximum there.
Take the largest of these finitely many maxima and scale back.
This proof uses only extremality for affine additive polynomials.

In fact \eqref{eq:extract} for all such tuples is equivalent to
separability of the completion \(\widehat K\) over \(K\). This means
that every such tuple stays independent over \(\widehat K^p\).
A nontrivial relation in the completion, normalized to have one
coefficient \(1\) and the others integral, contradicts
\eqref{eq:extract} by approximation. Conversely, take a shortest
tuple for which the estimate fails. A single coefficient always
satisfies the estimate. Normalize as above. With one fixed entry
equal to \(1\) the sums have arbitrarily high value. Choose
such vectors with sums of value at least \(\lambda\), indexed by
\(\lambda\in\Gamma_{\ge0}\). Their differences have that coordinate
zero, so the estimate for the shorter tuple shows that the vectors
form a Cauchy net. Their limit gives a relation in the completion.
Compare \cite[Remark~3.5.4(a)]{GGM}.

\begin{lemma}\label{lem:bounded}
Over any valued field \(K\) with separable completion, for every
additive polynomial map \(R\colon K^n\to K^m\), each bounded subset
of \(R(K^n)\) is contained in the image of a box.
\end{lemma}

\begin{proof}
Write \(R=\sum_i R_i(X_i)\) with leading terms \(a_i X_i^{q_i}\)
in its nonzero columns, where \(a_i\in K^m\) and each \(q_i\) is a
power of \(p\) in positive characteristic. Discard zero columns.
We first adapt the reduction of \cite[Lemma~3]{DriesKuhlmann}.
If \(\sum_i a_i c_i^{q_i}=0\) with some \(c_i\ne0\), choose \(j\)
of largest \(q_j\) in the support. For \(i\ne j\) in that support make
the simultaneous substitutions
\[
      X_i\longmapsto X_i+c_i(X_j/c_j)^{q_j/q_i},
      \qquad X_j\longmapsto X_j .
\]
This triangular automorphism lowers the degree of column \(j\) and
leaves the other columns unchanged. The sum of the degrees decreases.
At the end the principal part \(H(x)=\sum_i a_i x_i^{q_i}\) is injective
on \(K\)-points, since it is additive with trivial kernel. Undoing the
changes and inserting zeros takes bounded sets to bounded sets.
If no columns remain there is nothing to prove.

We claim that for some \(D\in\Gamma\),
\begin{equation}\label{eq:mixed}
          \nu(H(x))\le \mu(x)+D,\qquad
          \mu(x)=\min_i q_i v(x_i).
\end{equation}
Induct on \(\sum_i q_i\). If every \(q_i>1\), choose a \(K^p\)-basis
\((d_k)\) of the span of all entries of the \(a_i\). Write
\[
          H_j(x)=\sum_k d_k H_{jk}'(x)^p .
\]
The map \(H'=(H'_{jk})_{j,k}\) has exponents \(q_i/p\) and trivial
kernel. By \eqref{eq:extract} we have \(\nu(H(x))\le p\,\nu(H'(x))+C\),
so induction gives \eqref{eq:mixed}.

Otherwise the columns with \(q_i=1\) are linearly independent.
An invertible linear change of output coordinates alters the value
by at most a constant, by applying the matrix and its inverse.
In these coordinates write
\[
            H(u,z)=(u+B(z),A(z)),
\]
where \(u\) comprises the linear variables. With no \(z\) the claim
follows at once. Otherwise \(A\) is injective, since a vector in
its kernel could be paired with \(u=-B(z)\). Put
\(\mu_z=\min_{q_i>1}q_i v(x_i)\) and \(\eta=\nu(H(u,z))\) in these
coordinates. By induction \(\eta\le\nu(A(z))\le\mu_z+D_1\).
Also \(\nu(B(z))\ge\mu_z-D_2\) by the coefficient bounds, with
\(D_1,D_2\ge0\). Thus \(\nu(u)\ge\eta-D_1-D_2\), as required.

For each lower term \(aX_i^q\), \(q<q_i\), choose \(\theta\) sufficiently
negative that whenever \(v(x_i)<\theta\),
\(\nu(a)+qv(x_i)>D+q_i v(x_i)\). For \(v(x_i)\ge\theta\) its value
is at least \(\nu(a)+q\theta\). Hence for \(\mu(x)\) below a fixed
threshold all lower terms have value greater than \(\mu(x)+D\).
Then \(\nu(R(x))=\nu(H(x))\le\mu(x)+D\). A lower bound on \(\nu(R(x))\)
therefore bounds \(\mu(x)\) below, and hence bounds the inputs.
\end{proof}

Conversely, when \eqref{eq:extract} fails, the map
\(z\mapsto\sum_k d_k z_k^p\) is injective but the preimage of
\(\OO_K\) is unbounded. Indeed, multiply a normalized vector of
sufficiently high output value by a scalar of any prescribed negative
value. Thus separability is necessary for the lemma to hold for all maps.

In particular, for a scalar additive polynomial it suffices to assume
that all affine additive polynomials attain maximal value on integral
boxes. Indeed, for a target \(b\ne0\) only outputs of value at least
\(v(b)\) can improve on the origin. Apply Lemma~\ref{lem:bounded}
and rescale the resulting box. The target zero is attained.

\subsection*{Several outputs over an extremal field}

We first explain why an affine additive tuple admits a maximum of
\(\nu\) on every box. By \cite[Theorem~1.1]{AnscombeKuhlmann},
\(K\) is henselian and defectless, and \(\Gamma\) is a \(\Z\)-group
or divisible. In the first case let \(\epsilon\) be the least positive
value and \(v(t)=\epsilon\). For \(m\) outputs use
\[
            N(Y)=\sum_{j=1}^m t^{j-1}Y_j^m .
\]
For \(y\ne0\) the least term value is unique and lies between
\(m\nu(y)\) and \(m\nu(y)+(m-1)\epsilon\). Thus increasing \(\nu(y)\)
strictly increases \(v(N(y))\). If the residue field is not
algebraically closed, lift the homogenization of a monic polynomial
of degree \(d\) without a residue-field root. The resulting binary
form has value \(d\min\{v(y_1),v(y_2)\}\), by scaling and reduction.
Iterate it on pairs, padding with zeros to a power of two. In both
cases scalar extremality suffices.

In the remaining case the value group is divisible and the residue
field algebraically closed. Defectlessness gives that \(K\) is
algebraically closed. A maximal immediate extension is algebraically
closed as well, since any algebraic extension of it would be immediate.
By Robinson's model completeness theorem \cite{Robinson}, \(K\) is
elementary in this maximal field. For affine additive maps, which are
all we need, Corollary~\ref{cor:constrained} now gives even
Theorem~\ref{thm:extremal} by transfer. Indeed, for a fixed finite list
of conditions the existence of an optimizer is first order.

It follows that an affine additive tuple admits a maximum of \(\nu\)
also on a product of a box and unrestricted coordinates. Fix a baseline
input of finite precision, since infinite precision settles the question.
Among inputs at least as good, the contribution of the unrestricted
coordinates is bounded, by subtracting the bounded contribution of
the other coordinates and the constant. Apply Lemma~\ref{lem:bounded}
to the unrestricted part alone. All these outputs already occur
on a box.

\subsection*{The optimal slope for correcting equations}

We need to replace an approximate solution of a consistent affine
additive system by an exact one. Translating by a known solution
reduces the problem to \(Q(x)=0\) for an additive
map \(Q\). A correction of precision \(\gamma\) is a vector \(h\)
with \(\nu(h)\ge\gamma\) and \(Q(h)=Q(x)\), so that \(x-h\) is a zero.
For integral inputs, after clearing denominators, Moret-Bailly's
extension of Greenberg's theorem \cite[Theorem~1.2]{MB} gives a
sufficient precision \(N\gamma+C\) for some \(N\). Qualitatively,
openness onto the image also follows from Gabber, Gille and
Moret-Bailly \cite[Theorem~1.2(2)]{GGM}, by viewing the homomorphism
onto its algebraic image as a torsor under its kernel. We determine
the least slope, allowing inputs in the whole field.

Suppose \({\rm char}\,K=p>0\). A row \(X^p+aY^p\) with
\(a\notin K^p\) has zero linear part, yet over \(K\) it imposes
both \(X=0\) and \(Y=0\). To uncover all such linear conditions,
start with the \(K\)-span \(W_0\) of the rows of \(Q\). Write
\(\partial f\) for the linear part of \(f\). Fix a basis
\(\mathcal D\) of \(K\) over \(K^p\). For any additive row \(g\)
define its sections \(\sigma_d g\) by the finite expansion
\begin{equation}\label{eq:split}
       g-\partial g=\sum_{d\in\mathcal D}d\,(\sigma_d g)^p .
\end{equation}
At step \(j\) put
\[
       Z_j=\ker(\partial|_{W_j}),\qquad
       W_{j+1}=W_j+\gen{\sigma_d g:g\in Z_j,\ d\in\mathcal D}.
\]
It suffices to split a basis of \(Z_j\). Indeed, the sections of a
linear combination are linear combinations of the sections, as one
sees by expanding each scalar multiple of \(d\) in \(\mathcal D\).
The same argument in both directions permits any basis of the finite
coefficient span in each splitting. All the spaces \(W_j\) have the
same common zeros in \(K^n\), by independence over \(K^p\).

Let \(h_i\) be the largest exponent index of \(X_i\) in \(Q\), so
the highest power is \(X_i^{p^{h_i}}\). Set \(h_i=0\) for a missing
variable. All rows lie in the span of the \(X_i^{p^k}\) with
\(0\le k\le h_i\). Its subspace of rows with zero linear part has
dimension \(H=\sum_i h_i\). Each strict enlargement at step \(j\)
requires \(Z_j\ne Z_{j-1}\), with \(Z_{-1}=0\). Thus the spaces
stabilize at \(W=W_l\) for some \(l\le H\). Put
\begin{equation}\label{eq:depth}
       e=\min\{j:\partial W_j=\partial W\}.
\end{equation}
If \(Q\ne0\), then \(\partial W\ne0\). Otherwise \(W=Z_l\), so
every row in \(W\) is a linear combination of \(p\)-th powers of
rows in \(W\). Iteration makes every exponent divisible by arbitrarily
high powers of \(p\), which is impossible.

The distinction between \(e\) and the stabilization index matters.
For \(Q=(X^p-X,X^{p^2})\) the first splitting adds \(X^p\) to the
row space, but \(e=0\). The first row already has nonzero derivative.

\begin{maintheorem}\label{thm:slope}
Let \(K\) be a nontrivially valued henselian field of characteristic
\(p>0\) with separable completion. For each nonzero additive polynomial
map \(Q\colon K^n\to K^m\) there is \(C\in\Gamma_{\ge0}\) such that
for all \(\gamma\in\Gamma_{\ge0}\) and \(x\in K^n\),
\begin{equation}\label{eq:repair}
    \nu(Q(x))\ge p^e\gamma+C
       \quad\Longrightarrow\quad
    \exists\, h\in K^n\ \bigl(Q(h)=Q(x),\ \nu(h)\ge\gamma\bigr).
\end{equation}
For every sufficiently large \(\gamma\) there is
\(x\in\OO_K^n\) with \(\nu(Q(x))\ge p^e\gamma-C\) admitting no such
correction. Thus \(p^e\) is the least integer slope even on integral
inputs, and \(e\) is independent of the choices made in splitting.
\end{maintheorem}

\begin{proof}
For a space \(U\) of rows, write \(\nu(U(x))\) for the minimum of the
values on a fixed basis. A change of basis costs at most a constant,
by the bounds on the matrix and its inverse. For \(0\le j\le l\)
there are constants \(C_j\ge0\) such that for all \(\lambda\ge0\),
\begin{equation}\label{eq:propagate}
    \nu(Q(x))\ge p^j\lambda+C_j
       \quad\Longrightarrow\quad \nu(W_j(x))\ge\lambda .
\end{equation}
Indeed, take a subset of the original rows as a basis at step zero.
At step \(j\), a bound \(p\lambda+B_j\) on \(\nu(W_j(x))\) suffices
for the bound \(\lambda\) on \(\nu(W_{j+1}(x))\). Choose \(B_j\ge0\)
to cover expressing the chosen rows of \(Z_j\) in the basis and
applying \eqref{eq:extract} to each splitting. We may use a subset
of the enlarged list as the next basis. This gives
\(C_{j+1}=C_j+p^j B_j\).

Choose rows \(S\) in \(W_e\) whose linear parts form a basis of
\(\partial W\), and use them together with the chosen basis of
\(Z_l\) as a basis of \(W\), adjusting \(C_l\) if necessary.
At stabilization every basis row of \(Z_l\) is a linear combination
of \(p\)-th powers of rows in \(W\). Hence if \(S(y)=0\) and
\(r=\nu(W(y))\) is finite, we have \(r\ge pr-B\) for some fixed
\(B\ge0\). In particular
\[
            S(y)=0,\quad \nu(W(y))>B\quad\Longrightarrow\quad Q(y)=0 .
\]
This is why the later steps after \(e\) cost only a constant.

Let \(J\) be a right inverse of the linear part of \(S\).
Choose \(a\in K^\times\) of value \(\gamma+c\), where \(c\ge0\) is
fixed sufficiently large. For all integral \(u\),
\(\nu(aJu)\ge\gamma\) and \(\nu(W(aJu))>B\), and the map
\(U\mapsto a^{-1}S(aJU)\) has integral coefficients and identity
linear part. Indeed, its nonlinear terms acquire positive powers of
\(a\). By \eqref{eq:propagate} at \(e\) with
\(\lambda=\gamma+D\) for fixed \(D\) large enough, and at \(l\)
with fixed \(\lambda>B\), the hypothesis of \eqref{eq:repair} with
sufficiently large \(C\) gives
\(\nu(S(x))>v(a)\) and \(\nu(W(x))>B\). Multivariate Hensel
lifting at zero \cite{Hensel} gives an integral \(u\) with
\(S(aJu)=S(x)\). Apply the preceding implication to \(y=x-aJu\)
and take \(h=aJu\).

For sharpness put \(W_{-1}=0\). Choose \(u_0\in K^n\) annihilated
by \(\partial W_{e-1}\) and \(f\in W\) with
\(\partial f(u_0)\ne0\). We construct a polynomial vector
\[
         x(T)=u_0 T+\sum_{1\le i<e}u_i T^{p^i}
         \quad\text{such that}\quad
         Q(x(T))\equiv0\pmod {T^{p^e}}.
\]
For \(e=0\) the congruence is automatic. For \(e>0\) the linear
coefficient vanishes on \(W_{e-1}\). Inductively choose \(u_i\)
to kill the coefficient of \(T^{p^i}\) for all rows in
\(W_{e-1-i}\). Before adding \(u_i T^{p^i}\), this coefficient
already vanishes on \(Z_{e-1-i}\). Indeed, \eqref{eq:split} expresses
each basis row there using \(p\)-th powers of rows in \(W_{e-i}\),
whose coefficient at \(T^{p^{i-1}}\) has been killed. The coefficient
functional therefore factors through the linear parts. Its negative
is evaluation at some vector \(u_i\), by linear algebra. This choice
does not affect earlier coefficients. Additivity leaves only powers
of \(p\), which proves the congruence.

For \(v(t)=\gamma-D'\), with \(D'>0\) fixed and \(\gamma\) large,
\(x(t)\) is integral and the congruence gives
\(\nu(Q(x(t)))\ge p^e\gamma-C\) after increasing \(C\). Yet
\[
         v(f(x(t)))=\gamma-D'+v(\partial f(u_0)).
\]
Every \(h\) with \(\nu(h)\ge\gamma\) satisfies \(v(f(h))\ge\gamma-B'\)
for a fixed coefficient bound \(B'\). Choose \(D'>B'+v(\partial f(u_0))\).
Equality \(Q(h)=Q(x(t))\) would imply \(f(h)=f(x(t))\) by equality
of the kernels, a contradiction. Taking \(\gamma\) larger than any
fixed error bounds excludes every smaller integer slope.
\end{proof}

If separability of the completion fails, the normalized
vectors preceding Lemma~\ref{lem:bounded} have arbitrarily high output
value for an injective map and admit no correction of positive precision.

\subsection*{Imposing the equations}

Return to an extremal field. For every additive \(Q\) and
\(\gamma\ge0\) there is a threshold \(\delta\) such that
\(\nu(Q(x))\ge\delta\) guarantees a correction of precision \(\gamma\).
Use Theorem~\ref{thm:slope} in positive characteristic. In
characteristic zero take a linear right inverse on the image.
For the zero map take \(h=0\).

\begin{proof}[Proof of Theorem~\ref{thm:extremal}]
For each finite bound write \(g(x)=a y\), where \(v(a)=\alpha\)
and \(y\in\OO_K\) is a new variable. Keep equations for infinite
bounds. On the resulting product of free and integral coordinates,
write the constraints as \(Q(z)=c\) and the error as \(b-P(z)\),
absorbing constants so that both maps are additive.
If there are no constraints the box argument above suffices.

Take a feasible \(z_0\). We may suppose \(\rho=\nu(b-P(z_0))<\infty\).
If feasible precisions are unbounded, the tuple
\((b-P(z),Q(z)-c)\) has unbounded precision on the product, so its
maximum is infinite. Otherwise take an upper bound \(M\in\Gamma\)
on feasible precisions. Choose \(\gamma\ge0\) so large that
\(\nu(h)\ge\gamma\) implies \(\nu(P(h))>M\).
Take the corresponding \(\delta\) for \(Q\) and maximize
\[
               \nu\bigl(b-P(z),\,s(Q(z)-c)\bigr),
               \qquad v(s)=\rho-\delta ,
\]
on the product, using the box argument. Its maximum is at least
\(\rho\), so at a maximizer \(z\) we have
\(\nu(Q(z-z_0))\ge\delta\). The correction gives \(h\) with
\(\nu(h)\ge\gamma\) and \(Q(h)=Q(z-z_0)\). Now \(z-h\) is feasible,
including in its integral coordinates. Its error differs from that
at \(z\) by a vector of value greater than \(M\). Its precision is
therefore at least that of every feasible competitor.
\end{proof}

Arbitrarily many exact affine additive equations in the same variables
are allowed, since a finite subfamily generates their ideal. If
\(\Gamma\) has a least positive element \(\epsilon\), a strict lower bound at a finite
\(\alpha\) is a weak one at \(\alpha+\epsilon\).

\subsection*{The sharp bound for prescribed degrees}

There are two limits on the growth of \(W_j\). A row gives at most
\([K:K^p]\) sections, and each section lowers the available heights
by one. The combined bound is sharp.

\begin{corollary}\label{cor:profile}
Fix \(K\) as in Theorem~\ref{thm:slope}, positive integers \(n,m\),
and nonnegative integer height bounds \(h_1,\ldots,h_n\).
Among nonzero additive polynomial maps \(K^n\to K^m\) of degree
at most \(p^{h_i}\) in each \(X_i\), the maximum of the optimal
exponent \(e\) defined in \eqref{eq:depth} is
\begin{equation}\label{eq:profile}
        E=\sum_{j\ge0}\min\{n_j,mD^j\},\qquad
        n_j=\#\{i:h_i>j\},\qquad D=[K:K^p].
\end{equation}
Here \(D^0=1\), also for infinite \(D\).
\end{corollary}

\begin{proof}
Each strict step uses a new independent row in \(Z_l\), so
\(e\le\dim Z_l\). For an upper bound allow sections of all rows,
even ones with nonzero linear part. The span of all iterated sections
of the original rows, including the rows themselves, contains \(W\)
by the linear combination rule above. Let \(k\) be the first index
with \(n_k\le mD^k\). Sections of length less than \(k\) span a
space of dimension at most \(\sum_{j<k}mD^j\). Longer sections use
only monomials \(X_i^{p^s}\) with \(s\le h_i-k\). Project away
the linear terms. This projection fixes \(Z_l\), and the longer
sections now contribute at most \(\sum_i\max\{h_i-k,0\}\)
dimensions. The sum of the two bounds is \eqref{eq:profile}.

For equality we construct maps by induction on \(\sum h_i\).
When \(m\le n\), we arrange in addition that all linear parts are
independent if \(E=0\), and that the first vanishes and the others
are independent if \(E>0\). Put \(r=n_0\), ordering the variables
with positive bounds first. If \(r\le m\) and \(r>0\), use
\[
       X_r^{q_r},\qquad X_i^{q_i}-X_{i+1}\quad(1\le i<r),
       \qquad q_i=p^{h_i}.
\]
Fill the remaining rows with distinct unused variables, then zeros
if needed. The first \(r\) input coordinates are determined by the
output. On \(x_1=t,\ x_{i+1}=x_i^{q_i}\) for \(i<r\), with the other
coordinates zero and \(v(t)>0\), the output value is
\((\prod_{i\le r}q_i)v(t)\). A correction cannot have value above
\(v(t)\), so \(e=\sum_i h_i=E\). For \(r=0\) use a linear map of
full possible rank.

Now let \(r>m\). Use \(t=\min(r,mD)\) rows on the first \(r\)
variables with bounds \(h_i-1\). The induction hypothesis gives
a map \(R\) with exponent \(E-m\), by \eqref{eq:profile}. Partition
its rows into \(m\) nonempty blocks of size at most \(D\), keeping
the first row first. Denote the rows by \(R_{ia}\), where \(i\)
indexes blocks and \(a\) runs from \(1\) to the block size.
Using distinct basis elements \(d_a\in\mathcal D\) within each
block, form
\[
     T_i=\sum_a d_a R_{ia}^p,\qquad
     Q_i=T_i-R_{i+1,1}\quad(i<m),\qquad Q_m=T_m .
\]
These rows obey the original bounds. Their linear parts have exactly
one dependence, the vanishing of the last one.

The links \(R_{i+1,1}\) force the blocks to split in reverse order.
In detail, for \(0\le j\le m\), \(W_j(Q)\) is spanned by all
\(Q_i\) and the rows of the last \(j\) blocks of \(R\).
Indeed, for \(j<m\) one can replace \(Q_i\) for \(i\ge m-j\) by
\(T_i\) in this list. All remaining rows have independent linear
parts, since their linear parts come, up to sign, from distinct
rows of \(R\) other than \(R_{11}\). Thus \(Z_j(Q)\) is spanned by
these \(T_i\). Splitting them gives precisely the last \(j+1\)
blocks, proving the assertion by induction.

Consequently for \(a\ge0\),
\[
       W_{m+a}(Q)=W_a(R)+\gen{T_1,\ldots,T_m}.
\]
Indeed, the \(T_i\) have zero linear part and all their sections
already lie in \(W_0(R)\). Thus if \(e(R)>0\), the full space of
linear parts first occurs at \(m+e(R)\). If \(e(R)=0\), the linear
parts of \(R\) are independent and that of \(R_{11}\) is still
missing at step \(m-1\). In either case \(e(Q)=E\). Move the last
row to the first position for the auxiliary assertion.
\end{proof}

For a common bound \(h\), the maximum is \(h\min(n,m)\) over a
perfect field. At infinite \(p\)-degree and \(h\ge1\) it is
\(\min(n,m)+(h-1)n\). For an intermediate example, take
\(K=\F_2((t))\), \(n=4\), \(m=1\), \(h=2\). Here \(D=2\), so
\(E=1+2=3\). The construction gives
\[
      Q=(X_3^2+tX_4^2)^2+t(X_1^2+tX_2^2-X_3)^2 .
\]
Successive splitting shows that the kernel is zero, and
\(Q(s,0,s^2,0)=s^8\) exhibits the sharp slope \(8\).

\subsection*{When the threshold is attained}

For a nonzero additive map \(Q\), consider the precisions at which
one can still fail to find a correction of value strictly above
\(\gamma\). Put
\[
   T_Q(\gamma)=\{\nu(Q(x)):x\in K^n,\quad
      Q(x)\notin Q(\{h\in K^n:\nu(h)>\gamma\})\}.
\]
The strict inequality here allows a statement about a last failing
value even when the group is dense.

\begin{theorem}\label{thm:threshold}
Let \(K\) be a nontrivially valued henselian field of characteristic
\(p>0\). The following are equivalent.
\begin{enumerate}
\item[(i)] Every finite purely inseparable extension of \(K\) is defectless.
\item[(ii)] For every nonzero additive polynomial map \(Q\) between finite
powers of \(K\), there is \(\kappa\in\Gamma\) such that, for all
sufficiently large \(\gamma\in\Gamma\),
\begin{equation}\label{eq:threshold}
                  \max T_Q(\gamma)=p^e\gamma+\kappa ,
\end{equation}
where \(e\) is given by \eqref{eq:depth}.
\end{enumerate}
\end{theorem}

The field condition already has a characterization by best approximation
for sums of pure \(p\)-th powers \cite[Theorem~1.3]{KuhlmannDefect}.
To treat arbitrary systems we shall use the reduction of
Lemma~\ref{lem:bounded} at the opposite end of the degree range.
We raise the \emph{lowest} degrees by changes of variables that
preserve the values of small inputs.

\begin{proof}
We recall why (i) is equivalent to the existence of a separated
basis in every finite-dimensional \(K^p\)-subspace of \(K\).
For a finite extension with unique valuation extension, a valuation
basis exists precisely when the degree equals the product of the
value group index and the residue degree \cite{Cubides}. Indeed,
products of value coset representatives and lifts of a residue
basis are separated. Conversely, grouping a separated family by
value cosets and normalizing within each coset bounds each group
by the residue degree. A subspace of a space with a finite separated
basis inherits such a basis. For a nonzero vector \(a\) in the
subspace, choose a coordinate \(j\) realizing its value in that basis.
Projection \(y\mapsto(y_j/a_j)a\) never lowers values, so its
kernel splits off orthogonally. Now use induction on dimension.

Under (i), adjoining finitely many elements of \(K\) to \(K^q\)
for any power \(q\) of \(p\) gives a defectless extension, by the
isomorphism \(K\simeq K^q\) with values scaled by \(q\). Conversely,
the basis property for \(K^p\) iterates to \(K^q\). Expand finitely
many elements in a separated basis over \(K^p\), then expand the
finitely many coefficients in a separated basis over \(K^{p^2}\),
and continue. Products of successive basis vectors are separated
by successive minima. Pass to subspaces as above. Taking \(q\)-th
powers embeds any finite purely inseparable extension of \(K\)
into \(K\) for large enough \(q\), proving (i).

Assume (i). The basis property gives \eqref{eq:extract} by change
of basis, so Theorem~\ref{thm:slope} applies. We first remove the
small kernel without changing the best precision of a correction.
Take \(S\) as in that proof, with \(r\) rows. Choose \(r\) columns
of \(\partial S\) with nonzero determinant of least value, and let
\(\iota\colon K^r\to K^n\) insert these coordinates. Replacing \(S\)
by \((\partial S\,\iota)^{-1}S\) makes its linear part integral by
Cramer's rule and gives \(\partial S\,\iota=I_r\).

For each sufficiently small \(x\) there exists \(y\) with
\(\nu(y)\ge\nu(x)\) and \(S(\iota y)=S(x)\). For \(x\ne0\) take
\(v(a)=\nu(x)\) and solve
\(a^{-1}S(a\iota u)=a^{-1}S(x)\) by Hensel lifting. The right side
is integral and the left reduces to the identity. Then \(y=au\)
works, and for \(x=0\) use zero. The implication following
\eqref{eq:propagate} gives \(Q(\iota y)=Q(x)\). Conversely
\(R=Q\circ\iota\) is injective on a sufficiently small ball,
since equality of \(Q\)-values implies equality of \(S\)-values and
\(\nu(S(\iota y))=\nu(y)\) there. By \eqref{eq:repair} every
sufficiently small output in the image has such a representation.
For these outputs the unique small \(y\) gives the greatest possible
value of a preimage, since any better preimage could be projected
in the same way.

Write \(a_i X_i^{q_i}\) for the lowest term of each column of \(R\).
No column is zero. If \(\sum_i a_i c_i^{q_i}=0\) nontrivially,
choose \(j\) of largest \(q_j\) on the support and, among these,
of least \(v(c_j)\). Use the substitution in the proof of
Lemma~\ref{lem:bounded}. This time it raises the lowest degree of
column \(j\). Both the substitution and its inverse preserve \(\nu\)
on sufficiently small balls. Their linear coefficients are integral
and all higher terms there have value greater than the input value.
No lowest degree can exceed \(p^e\), even after any finite number of
these changes. Otherwise on that coordinate axis, at input value
\(\lambda\) sufficiently large, \eqref{eq:repair} would give a
preimage of value at least \(\lambda+\epsilon\) for fixed
\(\epsilon>0\), contradicting the preceding paragraph.
Thus the process stops with injective lowest part
\(H(y)=\sum_i a_i y_i^{q_i}\).
For sufficiently small nonzero \(y\) the transformed map has value
\(\nu(H(y))\), since \eqref{eq:mixed} bounds this above by
\(\min_i q_i v(y_i)+D\) and all higher terms have strictly larger value.

We can also separate the terms of \(H\) isometrically on a small
ball. Among the remaining columns take one of least degree \(q\)
and then of least coefficient value. Write its coefficient as \(a\).
The \(K^q\)-span of the remaining coefficient vectors, including
\(a\), has a separated basis by the basis property applied to their
entries and then to a subspace of a product. Project onto \(K^q a\)
as above. Subtract the projection \(a b_i^q\) from each other
coefficient \(a_i\). This is realized by subtracting
\(b_i y_i^{q_i/q}\) from the pivot variable for each such \(i\).
When \(q_i=q\) we have \(v(b_i)\ge0\), so these changes are again
isometries near zero. The remaining terms all lie in the kernel of
the projection, since \(K^{q_i}\subseteq K^q\). Repeat within it.
Injectivity excludes a zero column throughout. In the resulting
coordinates the output value is exactly
\[
                  \min_i\{\lambda_i+q_i v(y_i)\}
\]
near zero, for fixed coefficient values \(\lambda_i\).

For large \(\gamma\) the greatest failing value is therefore
\(\max_i(\lambda_i+q_i\gamma)\). Indeed, a small representative of
value at most \(\gamma\) has some coordinate of value at most
\(\gamma\), and the corresponding axis realizes each candidate.
Outputs outside the fixed small ball have bounded value and cannot
intervene. The maximum is eventually affine with slope \(\max_i q_i\).
For any fixed \(\epsilon>0\), Theorem~\ref{thm:slope} gives
\[
       p^e\gamma-C\le\max T_Q(\gamma)<p^e(\gamma+\epsilon)+C .
\]
Since \(\gamma\) can exceed any fixed element of \(\Gamma\), the
slope is \(p^e\).

Finally suppose (i) fails. Take a \(K^p\)-subspace of least finite
dimension lacking a separated basis. Write it as \(U+K^p b\) with
\(U\) of codimension one and separated basis \(a_i\). There is no
best approximation to \(b\) in \(U\), by the adjoining argument in
Lemma~\ref{lem:separated}. Rescale each \(a_i\) over \(K^p\) to have
\(v(a_i)\le v(b)\). The injective map
\[
                Q(z,y)=b y^p-\sum_i a_i z_i^p
\]
has no greatest output value on \(\nu(z,y)=0\). When \(v(y)>0\),
separation bounds the value by \(v(b)\). When \(v(y)=0\), divide
by \(y^p\). All approximations improving on \(v(b)\) occur this way,
since separation forces their coefficients to be integral.
By homogeneity the same failure holds on every sphere of value
\(\gamma\), and scaling up to this sphere can only improve the value
from any input of value at most \(\gamma\). By injectivity this
excludes a maximum of \(T_Q(\gamma)\), proving the converse.
\end{proof}

\section{Scope of the results}\label{sec:scope}

\subsection*{An imperfect non-extremal field}

Take \(K=\F_p((s))((t))\) with the composite valuation, first the
\(t\)-order and then the \(s\)-order of the leading coefficient.
It is maximal. Indeed, in a nest without a singleton, unbounded first
components of the radii give a common point by \(t\)-adic completeness.
Otherwise the first components have a maximum \(N\). Among the balls
at \(N\) the coefficients below \(N\) agree and the possible
coefficients at \(N\) form a nest of balls in \(\F_p((s))\). Choose
a common coefficient there. Higher coefficients are unrestricted.
This suffices since every ball with smaller first component contains
these balls.

The element \(t\) is not a \(p\)-th power. The group
\(\Z\oplus_{\rm lex}\Z\) is neither divisible nor a \(\Z\)-group,
since its quotient by the subgroup generated by the least positive
element is \(\Z\). Hence \(K\) is not extremal
\cite[Theorem~1.1]{AnscombeKuhlmann}, whereas Theorem~\ref{thm:main}
gives optimal approximation for every additive polynomial image.

\subsection*{Arbitrary polynomials}

The second part of Kuhlmann's 1999 question asks about arbitrary
polynomial images. The whole-field assertion fails already over the
maximal field \(\F_p((t))\). Following the construction of Azgin,
Kuhlmann and Pop \cite[Remark~3.2]{Azgin}, take
\[
                f(X,Y)=(XY-1)^2+tX^2 .
\]
When both summands are nonzero their valuations have opposite parity,
and they cannot vanish simultaneously. Thus \(f\) has no zero, whereas
\(f(t^n,t^{-n})=t^{2n+1}\) for every \(n\ge 1\).
The valuations are unbounded, so zero has no best approximation.
The relative balls centered at \(t^{2n+1}\) with bounds \(2n+1\) form
a nest with empty intersection, since their only common point in the
ambient field is zero.

For affine additive \(f\) over a maximal field,
Corollary~\ref{cor:constrained} applies also to \(X=\OO_K^n\).
The classification problem for extremal fields concerns all polynomials
on \(\OO_K^n\) \cite[\S 10]{KuhlmannSurvey}.

\subsection*{Variables and degrees}

One variable allows a stronger conclusion in Theorem~\ref{thm:realization}.
Over a maximal field take arbitrary polynomials, even of unbounded
degree, and choose \((x_t)\) and \(\mathcal U\) as in its proof.
There is \(x\in K\) such that for each \(c\in K\),
\(v(x-c)\ge v(x_t-c)\) on a member of \(\mathcal U\). Indeed, take
a best approximation to \([x_t]\) from \(K\) by the nest argument
of Lemma~\ref{lem:separated}. In a valued algebraic closure choose,
for each root \(r\), a best approximation \(c\in K\) to \(r\) in
the same way. Then
\[
          v(y-r)=\min\{v(y-c),v(c-r)\}\qquad(y\in K),
\]
since strict improvement would contradict the choice of \(c\).
Factor any nonconstant polynomial and intersect the finitely many
ultrafilter sets for its roots. Its value at \(x\) is at least
its value at \(x_t\) on this intersection. This proves the assertion.

In contrast, even height one does not suffice for a countably
infinite tuple. Put \(k=\F_p(u)\), with \(u\) transcendental, and
work in the maximal field \(k((t))\). The equations
\[
              x_i=u+x_{i+1}^p\qquad(i=0,1,\ldots)
\]
are finitely solvable by backward substitution, even with integral
inputs. An infinite solution would give, on taking constant
coefficients, \(a_i=u+a_{i+1}^p\) in \(k\). Thus
\(a_0-a_0^p-u=(a_j-a_j^p-u)^{p^j}\) for every \(j\).
The intersection of all \(k^{p^j}\) is \(\F_p\), as every pole order
would be divisible by every \(p^j\). But \(a_0-a_0^p\) cannot have a
simple pole at infinity.

Finally, let the valuation be nontrivial. An ultrapower contains an element
\(\varepsilon\ne 0\) such that \(v(\varepsilon)>\gamma\) for every
\(\gamma\in\Gamma\), by choosing representatives of increasing value
along the tails of \(\Gamma\). Every valuation-nondecreasing retraction onto \(K\) defined
at \(\varepsilon\) sends it to zero. Even if its domain contains
\(\varepsilon^{-1}\), it cannot preserve the equation
\(\varepsilon\varepsilon^{-1}=1\). Thus neither disequalities nor
general products of unknowns are covered by this argument.
The realization theorem gives no decision procedure for the full
first-order theory of \(\F_p((t))\) \cite[Open Problem~8]{KuhlmannSurvey}.

\subsection*{Finite checks}

The program compares separation with the existence of a bounded inverse
on two columns for \(67\,543\) weighted \(2\times 3\) matrices. Of these,
\(36\,424\) have rank two but fail separation. It tests coupled lifts over
truncated polynomial rings and counts semilinear fixed vectors over
\(\F_4\) and \(\F_9\). For Example~\ref{ex:common} it checks the best
precision for integral inputs modulo \(t^N\), \(1\le N\le 9\).
The proof is independent of these computations.

\subsection*{Formalization}

The Lean~4 archive \texttt{ValuedImages-lean4-e2e-v201.tar.gz}
contains proofs of all thirteen numbered results and of
Example~\ref{ex:common}. These results are Theorem~\ref{thm:main},
Theorems~\ref{thm:retraction} and~\ref{thm:realization},
Corollary~\ref{cor:constrained}, Lemmas~\ref{lem:cuts}--\ref{lem:frobenius},
Theorem~\ref{thm:extremal}, Lemma~\ref{lem:bounded},
Theorem~\ref{thm:slope}, Corollary~\ref{cor:profile} and
Theorem~\ref{thm:threshold}.

The formal statements use multiplicative valuations.
Theorem~\ref{thm:retraction} assumes an elementary extension.
For Lemma~\ref{lem:bounded} and Theorem~\ref{thm:slope} one may take
the completion as the complete extension in which independence over
the field of powers is preserved. Henselianity is expressed by
multivariate simple-root lifting. The unnumbered variants, the
alternative Hensel argument in Section~\ref{sec:construction},
the boundary examples and discussion in Section~\ref{sec:scope}
and the finite checks in \texttt{verify.py} lie outside this coverage.

\subsection*{Author contributions and use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.


\newpage
\begin{thebibliography}{10}
\setlength{\itemsep}{4pt plus 1pt minus 1pt}

\bibitem{AnscombeKuhlmann}
S.~Anscombe and F.-V.~Kuhlmann,
\doi{10.1017/jsl.2016.6}{Notes on extremal and tame valued fields},
\emph{J. Symbolic Logic} \textbf{81} (2016), no.~2, 400--416.
\href{https://arxiv.org/abs/1407.3759}{Authors' manuscript}.

\bibitem{Azgin}
S.~Azgin, F.-V.~Kuhlmann and F.~Pop,
\doi{10.1090/S0002-9939-2011-11020-7}{Characterization of extremal valued fields},
\emph{Proc. Amer. Math. Soc.} \textbf{140} (2012), no.~5, 1535--1547.

\bibitem{Cubides}
P.~Cubides Kovacsics, F.-V.~Kuhlmann and A.~Rzepka,
\doi{10.1016/j.jalgebra.2020.02.021}{On valuation independence and defectless extensions of valued fields},
\emph{J. Algebra} \textbf{555} (2020), 69--95.

\bibitem{DriesKuhlmann}
L.~van den Dries and F.-V.~Kuhlmann,
\doi{10.4153/CMB-2002-007-5}{Images of additive polynomials in \(\F_q((t))\) have the optimal approximation property},
\emph{Canad. Math. Bull.} \textbf{45} (2002), no.~1, 71--79.

\bibitem{Durhan}
S.~Durhan,
\doi{10.4171/149-1/10}{Additive polynomials over perfect fields},
in \emph{Valuation Theory in Interaction}, EMS Ser. Congr. Rep.,
European Mathematical Society, Z\"urich, 2014, 219--225.

\bibitem{GGM}
O.~Gabber, P.~Gille and L.~Moret-Bailly,
\doi{10.14231/AG-2014-025}{Fibr\'es principaux sur les corps valu\'es hens\'eliens},
\emph{Algebr. Geom.} \textbf{1} (2014), no.~5, 573--612.

\bibitem{Kaplansky}
I.~Kaplansky,
\doi{10.1215/S0012-7094-42-00922-0}{Maximal fields with valuations},
\emph{Duke Math. J.} \textbf{9} (1942), no.~2, 303--321.

\bibitem{KuhlmannList}
F.-V.~Kuhlmann,
\href{https://www.valth.eu/Probl.html}{Open Problem~2},
\emph{The Valuation Theory Home Page}, 4 February 1999.

\bibitem{KuhlmannPower}
F.-V.~Kuhlmann,
\doi{10.2307/2695043}{Elementary properties of power series fields over finite fields},
\emph{J. Symbolic Logic} \textbf{66} (2001), no.~2, 771--791.

\bibitem{KuhlmannAdd}
F.-V.~Kuhlmann,
\doi{10.1017/9781316755747.012}{Additive polynomials and their role in the model theory of valued fields},
in \emph{Logic in Tehran}, Lecture Notes in Logic, vol.~26,
Association for Symbolic Logic, 2006, 160--203.

\bibitem{KuhlmannDefect}
F.-V.~Kuhlmann,
\doi{10.1215/ijm/1318598666}{A classification of Artin--Schreier defect
extensions and characterizations of defectless fields},
\emph{Illinois J. Math.} \textbf{54} (2010), no.~2, 397--448.
\href{https://www.fvkuhlmann.de/CIASECDCOR.pdf}{Corrected text}.

\bibitem{Hensel}
F.-V.~Kuhlmann,
\doi{10.1080/00927871003789157}{Maps on ultrametric spaces, Hensel's lemma,
and differential equations over valued fields},
\emph{Comm. Algebra} \textbf{39} (2011), no.~5, 1730--1776.

\bibitem{KuhlmannSurvey}
F.-V.~Kuhlmann,
\href{https://arxiv.org/abs/2512.06386}{Model theory of tame valued fields and beyond: recent developments and open questions},
arXiv:2512.06386 (2025).

\bibitem{MB}
L.~Moret-Bailly,
\doi{10.1007/s00229-011-0510-5}{An extension of Greenberg's theorem to general valuation rings},
\emph{Manuscripta Math.} \textbf{139} (2012), nos.~1--2, 153--166.

\bibitem{Priess}
S.~Priess-Crampe and P.~Ribenboim,
\doi{10.1007/s11784-014-0157-4}{The approximation to a fixed point},
\emph{J. Fixed Point Theory Appl.} \textbf{14} (2013), no.~1, 41--53.

\bibitem{Robinson}
A.~Robinson, \emph{Complete Theories},
North-Holland, Amsterdam, 1956.

\end{thebibliography}
\end{document}